\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=0.90in,vmargin=0.95in,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{123F5B}
\definecolor{accent}{HTML}{006B67}
\usepackage[colorlinks=true,allcolors=accent,pdfauthor={Zhonghan Wang},pdftitle={Pairwise distinct permanental minors of random binary matrices}]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\per}{per}

\newcommand{\parttitle}[1]{\par\medskip\noindent{\large\bfseries\color{ink}#1}\par\nobreak\smallskip\noindent\ignorespaces}
\begin{document}
\setlength{\abovedisplayskip}{7pt}\setlength{\belowdisplayskip}{7pt}
\begin{center}
{\LARGE\bfseries\color{ink}Pairwise distinct permanental minors\\[3pt]of random binary matrices\par}
\vspace{9pt}
{\large Zhonghan Wang}\par
\smallskip
{\small 23 December 2026}
\end{center}

\begin{abstract}
In an $m\times m$ matrix of independent fair bits, the $m^2$ permanents
obtained by deleting one row and one column are pairwise distinct except
with probability $\exp(-\Theta(m))$. Thus the maximum possible number of
distinct permanental minors equals $m^2$ for every sufficiently large $m$.
We derive this from the anticoncentration theorem of Hunter, Kwan and
Sauermann by resampling a row or column used by only one of two minors.
\end{abstract}

\parttitle{1. The extremal question}
Write $Z(i,j)$ for the matrix obtained from $Z$ by deleting row $i$ and
column $j$, and put
\[
 M_{ij}=\per Z(i,j),\qquad
 \mathcal M(Z)=\{M_{ij}:1\le i,j\le m\},\qquad
 h(m)=\max_{Z\in\{0,1\}^{m\times m}}|\mathcal M(Z)|.
\]
Here $\per B=\sum_{\pi\in S_n}\prod_{i=1}^n B_{i,\pi(i)}$
for an $n\times n$ matrix $B$. All positions count, including those
with $Z_{ij}=0$. Brualdi and Shader \cite[Problem 4]{bs} asked for the order of
growth of $h(m)$. Wu, Tang and Dong \cite[Problem 2 and Theorem 1.3]{wtd}
settled the growth question by showing that, for $m\ge3$,
\[
 \max\{2m-3,\lfloor(m-1)^2/4\rfloor+2\}\le h(m)\le m^2.
\]
Our contribution is the eventual equality and its random version.
The only external probabilistic input is the independent-entry theorem
of Hunter, Kwan and Sauermann \cite[Theorem 1.2]{hks}.

\begin{theorem}\label{main}
Let $Z$ have independent entries uniform on $\{0,1\}$, and let $m\ge2$.
For the constant $c_{1/2}>0$ of \cite[Theorem 1.2]{hks},
\[
 2^{-m}\le \Pr\{|\mathcal M(Z)|<m^2\}
 \le \binom{m^2}{2}\exp\bigl(-c_{1/2}(m-1)/2\bigr).
\]
Consequently $h(m)=m^2$ for all sufficiently large $m$.
\end{theorem}

Equivalently, take a bipartite graph with two labelled parts of size $m$,
each possible edge present independently with probability $1/2$.
With probability $1-\exp(-\Theta(m))$, given this graph, the number of
perfect matchings remaining after deleting one vertex in each part uniquely
identifies the deleted pair. Indeed, a perfect matching contributes
exactly one unit to the permanent of the corresponding submatrix.
This statement gives neither an efficient decoding algorithm nor the
least order from which equality holds.

\newpage
\parttitle{2. Separating overlapping minors}
We use the following result of Hunter, Kwan and Sauermann
\cite[Theorem 1.2]{hks}. For every $0<p<1$ there is $c_p>0$ such that
if the entries of a real $n\times n$ random matrix $B$ are independent
and each entry has point probabilities bounded by $p$, then
\[
 \sup_{x\in\R}\Pr(\per B=x)\le \exp(-c_p n).
\]
The entries may have different distributions. This flexibility allows
one entire line of $B$ to consist of differences of bits.

\begin{proof}[Proof of Theorem~\ref{main}]
Fix $(i,j)\ne(k,\ell)$ and set $U=M_{ij}$, $V=M_{k\ell}$.
Use the following set of entries in the original coordinates.
\[
 D=\begin{cases}
 \{(k,b): b\ne j\}, & i\ne k,\\
 \{(a,\ell): a\ne i\}, & i=k.
 \end{cases}
\]
In the second case $j\ne\ell$. Thus $D$ forms a whole row or column of
$Z(i,j)$, and no entry of $D$ occurs in $Z(k,\ell)$.

Let $\mathcal F$ be generated by the entries outside $D$. Take fresh
independent fair bits, independent of $Z$, and replace just the entries
in $D$ by these bits to obtain a second value $U'$. Given $\mathcal F$,
$V$ is fixed and $U,U'$ are independent with the same law. Writing
$r=\Pr(U=V\mid\mathcal F)$ gives
\[
 \Pr(U=V)^2=(\E r)^2\le\E r^2
 =\Pr(U=V=U')\le\Pr(U-U'=0).
\]

By linearity in the selected row or column, $U-U'=\per B$, where $B$
is $Z(i,j)$ with each selected bit replaced by that bit minus its fresh
copy. Under the unconditional law the entries of $B$ are independent,
since each uses a disjoint set of independent bits. Each difference has
probabilities $1/4,1/2,1/4$ at $-1,0,1$, respectively. All other entries
are fair bits. Applying the quoted theorem to this unconditional law
with $p=1/2$ and $n=m-1$ gives
\[
 \Pr(U=V)^2\le\Pr(\per B=0)\le \exp(-c_{1/2}(m-1)).
\]
Taking square roots yields $\Pr(U=V)\le\exp(-c_{1/2}(m-1)/2)$.

A union bound over all unordered pairs proves the upper estimate.
The first two rows of $Z$ coincide with probability $2^{-m}$, forcing
$M_{1j}=M_{2j}$ for every $j$. This proves the lower estimate. Since
$\log\binom{m^2}{2}=O(\log m)$, the upper bound tends to zero exponentially.
In particular a matrix attaining $m^2$ exists for each sufficiently large $m$.
\end{proof}

\par\smallskip\noindent{\footnotesize\textbf{Contributions.} Zhonghan Wang directed the research, set its goals and verification criteria, and takes responsibility for the paper. OpenAI Codex developed the argument, checked sources, wrote verification code and drafted the text. Google Gemini separately reviewed the anonymized proof.\par}

\end{document}